\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=.94in,bottom=.94in,headheight=15pt,headsep=19pt,footskip=31pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\usepackage[scaled=.93]{helvet}
\definecolor{ink}{HTML}{1A3042}
\definecolor{accent}{HTML}{13615E}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
  pdftitle={Real sum-product estimates via repeated quotients},
  pdfauthor={Mika Sheffer},
  pdfsubject={Lower bounds for the size of sumsets and product sets over the reals},bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Real sum--product estimates via repeated quotients}
\author{Mika Sheffer}
\date{}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\thispagestyle{plain}
\begin{center}
{\color{ink}\bfseries\fontsize{21}{26}\selectfont Real sum--product estimates\\ via repeated quotients\par}
\vspace{9pt}
\makeatletter
{\large\@author\par}
\makeatother
\end{center}
\begin{abstract}
In his famous 2009 paper, Solymosi showed that every set $A$ of $n$ real numbers satisfies
$\max\{|A+A|,|AA|\}\ge n^{1+\alpha-o(1)}$ with $\alpha\approx 0.3333$.
After a series of improvements spanning 17 years, Zhang, Wang and Zeng obtained the bound $\alpha\approx 0.3366$.
We raise $\alpha$ to approximately $0.3885$. In particular, for all sufficiently large $n$,
\[
  \max\{|A+A|,|AA|\}\ge n^{1.3885}.
\]

Our first, simpler argument gives $|A+A|^5|AA|^8\ge n^{18-o(1)}$ and hence $\alpha\approx 0.3846$.
We reduce the problem to sets of positive algebraic numbers and use a Cauchy determinant to find many pairs whose quotients have few representations.
To obtain the stronger bound, we analyze which pairs can be scaled by the same factor while remaining in the set.
This finer count yields $|A+A|^{190}|AA|^{299}\ge n^{679-o(1)}$.
\end{abstract}
\begingroup
\small
\begin{quotation}
\noindent\textbf{Disclaimer.}
Under human direction, OpenAI's ChatGPT derived the proposed bounds, developed the arguments and drafted this paper. Computer checks cover the exponent calculations and selected finite cases. The proofs await independent verification.
\end{quotation}
\endgroup

\section{Introduction}\label{sec:intro}
For a finite set $A\subset\mathbb R$ write
\[
 A+A=\{a+b:a,b\in A\},\qquad AA=\{ab:a,b\in A\},
 \qquad n=|A|,\quad S=|A+A|,\quad P=|AA|.
\]
How small can both $S$ and $P$ be? The question originates in the work of Erd\H{o}s and Szemer\'edi on integers~\cite{ES}. For real sets, Solymosi~\cite{Sol} used a bound on multiplicative energy to prove $\max(S,P)\ge n^{\gamma-o(1)}$ with $\gamma\approx 1.3333$. Subsequent values of $\gamma$, rounded to four decimal places, include $1.3350$ due to Rudnev and Stevens~\cite{RS}, $1.3356$ due to Cushman~\cite{Cush}, and $1.3366$ due to Zhang, Wang and Zeng~\cite{ZWZ}. In the other direction, Bloom, Sawin, Schildkraut and Zhelezov~\cite{BSSZ} constructed arbitrarily large real sets with $\max(S,P)\le n^{2-c}$ for an absolute $c>0$.

Our first result is the following weighted inequality.
\begin{theorem}\label{thm}
For every finite set of $n$ real numbers,
\[
       S^5P^8\ge n^{18-o(1)}.
       \qquad\text{In particular, for all sufficiently large $n$,}\qquad
       \max(S,P)\ge n^{1.3846}.
\]
\end{theorem}

Our refinement raises the exponent from $1.3846$ to $1.3885$.
\begin{theorem}\label{thm:strong}
For every finite set of $n$ real numbers,
\[
       S^{190}P^{299}\ge n^{679-o(1)}.
       \qquad\text{In particular, for all sufficiently large $n$,}\qquad
       \max(S,P)\ge n^{1.3885}.
\]
\end{theorem}

For the indicated weights, neither right-hand exponent can be increased. Indeed, for $A=\{2^j:1\le j\le n\}$ we have $S=n(n+1)/2$ and $P=2n-1$. This example does not give sharpness for the unweighted maximum.

\subsection{The two steps of the argument}
Assume for the moment that $A$ is positive. Write $B=\log A$, so $|B+B|=P$, and put
\[
           r(t)=|\{(x,y)\in B^2:x-y=t\}|.
\]
A large value of $r(t)$ means that the quotient $e^t$ has many representations. Our starting point is a uniform estimate. In every nonempty $C\subseteq B$, many pairs $x,y$ should satisfy $r(x-y)\lesssim S/|C|$. The multiplicity is measured in the whole set $B$. We prove this estimate for a class of algebraic sets using the arithmetic of $1/(1+e^t)$ and a Cauchy determinant.

The usefulness of having the estimate for every $C$ is already visible if $C$ is an intersection of two translates. A pair in $C$ and its translate give two representations of the same difference. This observation lets us cap the multiplicity at $\sqrt S$ without losing more than a subpower factor in the energy needed for Theorem~\ref{thm}. For Theorem~\ref{thm:strong} we keep track of which pairs can be translated by the same amount.

The other step is to justify the algebraic hypothesis. The general problem of preserving polynomial relations while reducing the size of algebraic representatives was studied by Wooley~\cite[Section~5]{Wooley}. Here we work with the two particular relations of equality of sums and equality of products. The smallness of $SP$ will let us reduce the number of real parameters before passing to algebraic numbers.

 For a number field $K\subset\mathbb R$ and $w\in K$ let $d(w)$ be the least positive integer such that $d(w)w$ is an algebraic integer. A collection of nonzero elements of $K$ is \emph{controlled} at scale $n$ if
\[
 [K:\mathbb Q],\qquad \log d(w),\qquad
 \max_{\sigma:K\hookrightarrow\mathbb C}\big|\log|\sigma(w)|\big|
 \quad\text{are all at most }n^{o(1)}
\]
uniformly over the collection. The field is common to all its elements but can vary with $n$.

\begin{proposition}[Algebraic model]\label{lem:model}
Fix $\epsilon>0$. Let $A$ be a set of $n$ positive real numbers satisfying $SP\le n^{3-\epsilon}$. For all sufficiently large $n$ there is a subset $A_0\subseteq A$ of size at least $n/2$ and an injection $\phi$ from $A_0$ to a controlled set of positive algebraic numbers such that, for $a,b,c,d\in A_0$,
\begin{align*}
 a+b=c+d&\quad\Longleftrightarrow\quad
     \phi(a)+\phi(b)=\phi(c)+\phi(d),\\
 ab=cd&\quad\Longleftrightarrow\quad
     \phi(a)\phi(b)=\phi(c)\phi(d).
\end{align*}
The bounds in the definition of control are uniform for fixed $\epsilon$.
\end{proposition}

\begin{proof}[Reduction to controlled sets]
Theorems~\ref{thm} and~\ref{thm:strong} have the form $S^aP^b\ge n^{2a+b-o(1)}$ with $b\ge a$. If one fails by a fixed power along a sequence, keep the larger nonzero sign class and reflect it if needed. The two cardinalities cannot increase. Renaming the size $n$ and reducing the fixed power if necessary, we obtain a positive set with
\[
                 (SP)^aP^{b-a}\le n^{2a+b-\delta}
\]
for fixed $\delta>0$. Since $P\ge n$, we have $SP\le n^{3-\delta/a}$. By Proposition~\ref{lem:model} the same failure, with a possibly smaller fixed power, persists for a controlled set of size at least $n/2$. This proves the reduction.
\end{proof}

\paragraph{Organization.}
Sections~\ref{sec:prime} and~\ref{sec:count} give an explicit finite estimate for positive algebraic sets. Sections~\ref{sec:entropy}--\ref{sec:sample} prove Proposition~\ref{lem:model}, completing the shorter proof. The remaining sections give the refinement. The only external structural result used in the model is the entropy theorem of Cohen and Zakharov~\cite[Theorem~1.2]{CZ}. We derive the conditional version we need.

\paragraph{Conventions.}
Unless a base is specified, $\log$ is natural. We write $\ll$ and $\asymp$ for inequalities up to constant factors, and $\lesssim$ and $\gtrsim$ when we allow factors $n^{o(1)}$ uniform in the auxiliary sets. All assertions with $o(1)$ are as $n\to\infty$. A dyadic level at $L$ means the values in $[L,2L)$, with $L$ a power of two. All tuples are ordered, and repetitions are allowed unless excluded explicitly.

\section{An arithmetic test for repeated quotients}\label{sec:prime}
The result of this section and the next has no hypothesis on $SP$. To state it with explicit constants, let $A$ consist of $n\ge2$ positive elements of a number field $K\subset\mathbb R$. Choose $F$ at least as large as $16$, $1+\log_2 n$, $[K:\mathbb Q]$ and both quantities
\begin{equation}\label{eq:F}
 \log d(w),\qquad \max_{\sigma:K\hookrightarrow\mathbb C}|\log |\sigma(w)||,
 \qquad w\in A\cup\left\{\frac{1}{a+b},\frac{b}{a+b}:a,b\in A\right\}.
\end{equation}
\begin{theorem}[Finite estimate]\label{thm:finite}
With $A$ and $F$ as above,
\[
       S^5P^8\ \ge\ \frac{n^{18}}
       {2^{38}F^{120}\exp\!\big(24\sqrt{\log n\log F}\big)}.
\]
\end{theorem}

For a controlled set one may take $F=n^{o(1)}$. To see this, let $D=[K:\mathbb Q]$ and let $N$ denote the field norm. For a nonzero algebraic integer $z\in K$, the characteristic polynomial of multiplication by $z$ shows that $N(z)$ is a nonzero integer and $N(z)/z$ is integral. In particular
\[
             d(1/w)\ \mid\ |N(d(w)w)|.
\]
If the logarithms of the denominator and the conjugate moduli of $w$ are bounded above by $f$, this norm is at most $\exp(2Df)$ in absolute value. Its lower bound of one controls each conjugate from below by bounding the other $D-1$ factors from above. Thus boundedly many additions, multiplications and divisions of controlled numbers give controlled nonzero results whenever defined. For sums and products one uses the product of the clearing integers.

\subsection{The determinant argument}
Put $B=\log A$ and $r(t)=|B\cap(B+t)|$. We will also use the test on two different lists. The following formulation keeps track of which set defines the multiplicity.

\begin{lemma}[Quotient test]\label{lem:prime}
Let $C,C'$ be nonempty sets of logarithms of positive elements of $K$, each of size at most $n^2$. Suppose $F$ also bounds the two quantities in \eqref{eq:F} for the elements of $\exp C,\exp C'$ and for $b/(a+b)$ with $a\in\exp C$, $b\in\exp C'$. Put $H=F^6$. Then at least $|C||C'|/H$ pairs in $C\times C'$ satisfy
\begin{equation}\label{eq:test}
                    r(x-y)\le\frac{HS}{\min(|C|,|C'|)}.
\end{equation}
In particular, the original choice of $F$ suffices when $C,C'\subseteq B$.
\end{lemma}

\begin{proof}
It suffices to consider lists of equal size $T$. For unequal sizes average over uniform subsets of the larger set of size equal to the smaller. Write $R=HS/T$. If $T\le H$ then $r\le n\le R$, so suppose $T>H$.

\emph{Common denominators.}
Let $L$ be the least common multiple of the integers $d(1/(1+q))$ over $q\in A/A$ with $r(\log q)>R$. Take $L=1$ for an empty list. We claim
\begin{equation}\label{eq:lcm}
                     R\log L\le 2SF .
\end{equation}
For each rational prime dividing $L$, choose a quotient $q$ attaining its largest exponent in $L$. For every representation $a/b=q$ in $A$,
\[
          d(1/(1+q))\mid d(b)d(1/(a+b)),
\]
since $1/(1+q)=b/(a+b)$ and the clearing integers form an ideal of $\mathbb Z$. For this fixed $q$ the values of $b$ are distinct, and so are the values of $a+b=(1+q)b$. The valuation of $L$ at the chosen prime, multiplied by $R$, is therefore at most the valuation of
\[
              \prod_{b\in A} d(b)\prod_{w\in A+A}d(1/w).
\]
Weighting by the logarithm of each prime gives \eqref{eq:lcm}, since $n\le S$.

\emph{A small determinant.}
List the elements of $\exp C$ and $\exp C'$ in increasing order as $a_i$ and $b_i$, respectively. The Cauchy determinant identity gives
\[
 0<\Delta=\det\left(\frac{b_j}{a_i+b_j}\right)_{i,j=1}^{T}
   =\prod_i\frac{b_i}{a_i+b_i}\prod_{i<j}
      \frac{(a_j-a_i)(b_j-b_i)}{(a_i+b_j)(a_j+b_i)} .
\]
Every pair factor is at most $1-a_i/a_j$. The logarithms of the $a_i$ lie in $[-F,F]$, so at most $3F$ unit intervals suffice to bin them. By Cauchy--Schwarz at least $T^2/(6F)-T/2\ge T^2/(8F)$ unordered pairs lie in the same bin. Their factors are at most $1-e^{-1}<e^{-1/3}$, whence
\[
                      \log\Delta\le-T^2/(24F).
\]

\emph{Taking norms.}
Let $M$ count entries with $r(\log(a_i/b_j))\le R$. Every other entry has denominator dividing $L$, because $a_i/b_j$ then belongs to $A/A$ with more than $R$ representations. Multiplying $\Delta$ by $L^T$ and by the product of the denominators of the $M$ entries makes it an algebraic integer, term by term in the determinant expansion. Each other embedding bounds the original determinant in modulus by $T!\exp(TF)$. The cleared determinant has absolute norm at least one. Using \eqref{eq:lcm} and $T\le n^2$ gives
\[
 \frac{T^2}{24F}\le F\big(T\log L+MF+\log T!+TF\big)
           \le 2T^2/F^4+MF^2+3TF^2 .
\]
Since $F\ge16$ and $T>F^6$, we obtain $M\ge T^2/(32F^3)\ge T^2/H$.
\end{proof}

For controlled $A$, the auxiliary lists in Lemma~\ref{lem:prime} can be taken from $B$ or $B-B$. Indeed their exponentials lie in $A$ or $A/A$, and one may enlarge $F$ uniformly to cover all these elements and the required ratios. Its size remains $n^{o(1)}$. The common denominator in \eqref{eq:lcm} is still formed from $A$ alone.

\section{Capped multiplicities and three-term energy}\label{sec:count}
Throughout this section we need just the case $C=C'\subseteq B$ of Lemma~\ref{lem:prime}. The argument works for any $H\ge\max(16,1+\log_2 n)$ for which that assertion holds. Write $r_C(t)=|C\cap(C+t)|$ and $r=r_B$. We work with the capped multiplicity
\[
                   R(t)=\min\{r(t),\sqrt S\}.
\]

\begin{lemma}\label{lem:transfer}
For $C\subseteq B$, $L>0$ and any set $E$ on which $r_C(t)\ge L$,
\begin{equation}\label{eq:transfer}
            \sum_{t\in E}r_C(t)^2\le H\sum_{q:r(q)\le HS/L}r_C(q)^2.
\end{equation}
Consequently
\begin{align}
      \sum_t r(t)^3&\le 2H^3n^2S,\label{eq:cube}\\
      \frac{|C|^4}{P}\le\sum_q r_C(q)^2&\le 2H^2\sum_q r_C(q)R(q).\label{eq:cap}
\end{align}
\end{lemma}
\begin{proof}
For $t\in E$ apply the test inside $C\cap(C+t)$. At least $r_C(t)^2/H$ pairs $x,y$ satisfy $r(x-y)\le HS/L$. The representations $(x,y)$ and $(x-t,y-t)$ of $q=x-y$ in $C$ determine the original pair and $t$. This proves \eqref{eq:transfer}.

For $C=B$ and $E$ one dyadic level at $L$ the contribution to $\sum r^3$ is at most
\[
                2LH\sum_{q:r(q)\le HS/L}r(q)^2
                \le 2LH(HS/L)n^2.
\]
There are at most $H$ nonzero levels. For \eqref{eq:cap}, terms with $r_C(t)\le\sqrt S$ are already bounded by $r_C(t)R(t)$. Transfer the other terms with $L=\sqrt S$. On the right $r_C(q)\le r(q)\le H\sqrt S$, so $r_C(q)\le H R(q)$. This gives the coefficient $1+H^2\le2H^2$. Finally $\sum r_C^2$ also counts equal sums in $C+C$. Use Cauchy--Schwarz and $|C+C|\le P$.
\end{proof}

\begin{lemma}\label{lem:sum3}
Put $w(f)=\sum_{x\in B}r(x-f)$ and $T_3=\sum_f w(f)^2$. For every $\omega>0$,
\begin{equation}\label{eq:T}
                         T_3\le 4H^{3+3/\omega} n^{3+2\omega} S.
\end{equation}
\end{lemma}
\begin{proof}
For each nonempty dyadic level $Q$ of $r$ at $L$, put $r_Q=r\mathbf1_Q$ and $w_Q(f)=\sum_{x\in B}r_Q(x-f)$. Among these levels choose one maximizing $L^{-\omega}\|w_Q\|_2$. The factor $L^{-\omega}$ favors the smaller multiplicities.

Set $\Lambda=2H^{1+3/\omega}$. We claim $\|w_Q\|_2^2\le 2\Lambda Sn^3$. Otherwise the terms with $w_Q(f)>\Lambda S$ carry more than half of the squared mass, since $\sum_f w_Q(f)\le n^3$. For such an $f$ the set of contributing $x$ has size at least $\Lambda S/(2L)$. Apply the quotient test to that set. The weights $r_Q(x-f)r_Q(y-f)$ differ by a factor of at most four, so at least $1/(4H)$ of this square remains on pairs satisfying $r(x-y)\le 2HL/\Lambda$.

Taking one common dyadic level $Q'$ at $L'\le2HL/\Lambda$ for $x-y$ gives
\begin{align*}
 \frac{\|w_Q\|_2^2}{8H^2}
 &\le\sum_{p,t}r_Q(p)r_Q(p-t)r_{Q'}(t)\\
 &\le\sum_{p,t}r_Q(p)r_{Q'}(t)r(p-t)
 =\langle w_Q,w_{Q'}\rangle .
\end{align*}
In the first sum $p=x-f$ and $t=x-y$. For fixed $p,t$ there are $r(t)$ choices of $x,y$, and then $f$ is determined. For the last equality expand the inner product with $p=x-f$ and $t=y-f$. Cauchy--Schwarz now contradicts the maximizing property, since
\[
       \|w_{Q'}\|_2\le(L'/L)^\omega\|w_Q\|_2
               \le H^{-3}\|w_Q\|_2<\frac{\|w_Q\|_2}{8H^2}.
\]
This proves the claim. Every level has norm at most $n^\omega\|w_Q\|_2$. Apply the triangle inequality to $w$ and use the bound of $H$ on the number of levels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Let $p(u)$ count representations of $u$ as a sum in $B+B$, and let $m(u,v)$ count triples $(x,y,z)\in B^3$ with $x+z=u$ and $y+z=v$. Call a sum popular when $p(u)\ge n^2/(4P)$, and put
\[
                C_z=\{x\in B:x+z\text{ is popular}\}.
\]
At most $n^2/4$ ordered pairs give unpopular sums. Thus at least $n/2$ of the sets $C_z$ have size at least $n/2$. Writing a star for two popular sums, we get from \eqref{eq:cap}
\begin{equation}\label{eq:mass}
 \sum_{u,v}^{*}m(u,v)R(u-v)
   =\sum_{z\in B}\sum_q r_{C_z}(q)R(q)
   \ge \frac{n^5}{64H^2P}.
\end{equation}

There are two identities for the upper bound,
\[
 \sum_{u,v}m(u,v)^2=\sum_t r(t)^3,\qquad
 \sum_{u,v}p(u)p(v)r(u-v)=T_3 .
\]
In the first, two triples with the same image differ by shifts $t,t,-t$. In the second, both sides count equalities of two three-term sums, since $w(f)$ counts representations of $f$ as $x+y-z$. By weighted Cauchy--Schwarz, the square of the left side of \eqref{eq:mass} is at most
\begin{align*}
 \left(\sum_{u,v}m(u,v)^2R(u-v)\right)
 \left(\sum_{u,v}^{*}R(u-v)\right)
 &\le \sqrt S\left(\sum_t r(t)^3\right)\frac{16P^2}{n^4}T_3\\
 &\le (2H^3n^2S^{3/2})\frac{16P^2}{n^4}
           (4H^{3+3/\omega}n^{3+2\omega}S).
\end{align*}
The first factor uses the cap, the second uses $R\le r$ and popularity. Rearranging and squaring gives
\[
 n^{18}\le 2^{38} H^{20+6/\omega}n^{4\omega} S^5P^8 .
\]
Substitute $H=F^6$ and $\omega=3\sqrt{\log F/\log n}$.
\end{proof}

For controlled sets, \eqref{eq:cube} and \eqref{eq:T} give $\sum r^3\lesssim n^2 S$ and $T_3\lesssim n^3 S$ by letting the fixed $\omega$ tend to zero. Also Theorem~\ref{thm:finite} gives $S^5P^8\ge n^{18-o(1)}$. To complete the proof of Theorem~\ref{thm} it remains to prove Proposition~\ref{lem:model}.

\section{Short coordinates for the summands}\label{sec:entropy}

We now prove the algebraic model. There are two distinct requirements on a useful representation of the additive structure. First we need few coordinates. Second, the coefficients in those coordinates must have small bit length. We first build short coefficients with a relatively large number of coordinates, and then reduce the number of coordinates by refining the partition. The new classes may have unrelated offsets. The next section explains how to remove those offsets using products.

Write $H$ for Shannon entropy in bits and use a prime for an independent copy.
In this section a rational number is \emph{short} if its numerator and denominator have $(\log n)^{O_\delta(1)}$ bits.

\begin{lemma}\label{lem:coordinates}
For fixed $0<\delta<1$ and sufficiently large $n$, let $X$ be uniform on a set $A$ of $n$ reals. There is a partition $i$ of $A$ with
\begin{equation}\label{eq:partition}
 H(i(X),i(X')\mid X+X')\le \delta\log_2 n
\end{equation}
and a representation
\[
 x=b_{i(x)}+L_x(z_*),\qquad z_*\in\mathbb R^r,\qquad r=O_\delta(\log n),
\]
where $b_{i(x)}$ depends only on the part and the linear forms $L_x$ have short rational coefficients. The data $x+y,i(x),i(y)$ determine $L_x+L_y$ as a formal linear form.
\end{lemma}

\begin{proof}
We first allow a power of $\log n$ coordinates, then reduce to $O_\delta(\log n)$.
Put $N=\log_2 n$ and $\eta=\delta/4$.

\par\noindent\textit{Step 1. Entropy of sums of many copies.}
Over all finite side information $I$ coupled with $X$, take a choice within $1/N$ of maximizing
\[
 \Phi= H(X,X'\mid X+X',I,I')-\eta H(X\mid I).
\]
Since the first term of $\Phi$ drops by the conditional mutual information below and the penalty can improve by at most $\eta N$, comparison with constant $I$ gives
\begin{equation}\label{eq:information}
 I_{\rm mut}((X,X');(I,I')\mid X+X')\le \eta N+1/N,
\end{equation}
where $I_{\rm mut}$ denotes mutual information.
For $m$ independent copies $(X_j,I_j)$ put $S_m=\sum_jX_j$ and $h_m=H(S_m\mid I^m)$. We claim
\[
 \frac{h_{2m}}{2m}\le (1-\eta/2)\frac{h_m}{m}+\frac1{2N}.
\]
Indeed, given the two lists of side information and the vector of coordinate sums $X^m+X'^m$, the entropy of the two input vectors is $m(\Phi+\eta h_1)$.
Revealing $S_m,S'_m$ reduces this by at most $2h_m-h_{2m}$, since their sum is already known.
Expand the remaining entropy in coordinate pairs in order. For an upper bound, at step $j$ keep only the $j$th sum and the two independent copies of the side information $J_j=(I^m,S_m,X_{<j})$. The term is at most
$\Phi+1/N+\eta H(X_j\mid J_j)$ by the choice of $I$. Summing these upper bounds and comparing with the entropy before revealing $S_m,S'_m$ gives
\[
 m(\Phi+\eta h_1)-(2h_m-h_{2m})
 \le m(\Phi+1/N)+\eta\sum_{j=1}^mH(X_j\mid J_j).
\]
Since
$\sum_j H(X_j\mid J_j)=mh_1-h_m$, the claim follows.
After $j$ iterations we have $h_{2^j}/2^j\le (1-\eta/2)^j N+1/(\eta N)$. Thus $h_m/m=o(1)$ for some power of two $m=N^{O_\delta(1)}$.

\par\medskip\noindent\textit{Step 2. A representation with short differences.}
Given $I^m$, draw two candidates independently from each conditional law and take one per coordinate by independent fair bits. For coordinate $j$ let $D$ list the candidates at all other positions. Partition $A$ into components by joining points whose difference is a $\{0,\pm1\}$-combination of $D$. If the two candidates at $j$ are in different components, their choice is determined by $S_m$ and all candidate lists, since changing that choice cannot be offset in the other positions.
Given the lists and $I^m$ the readable positions are specified in advance and their bits are independent. If $R$ counts them and $\mathcal D$ lists all candidates, then
$\mathbb E R\le H(S_m\mid I^m,\mathcal D)\le h_m$.
Fix $j$ and an outside list $D$ for which the disagreement probability is $o(1)$, using independence of $D$ from the data at $j$. Write $J(x)$ for the resulting component. Given $I$, we can predict $J(X)$ from a fresh conditional draw with error $o(1)$. This gives $H(J(X)\mid I)\le1+o(N)$ by recording the error bit and, only on error, the correct part. The fresh draw is conditionally independent of $X$ given $I$. Hence \eqref{eq:information} gives
\[
 H(J(X),J(X')\mid X+X')\le\eta N+o(N).
\]

Choose a base point in each component. Along simple paths from it we get
$x=b_{J(x)}+v_x\cdot D$ with integral coordinates bounded by $n$.
In the rational coordinate space factor out the span of all
$v_x+v_y-v_u-v_w$ with $x+y=u+w$, $J(x)=J(u)$ and $J(y)=J(w)$.
Evaluation at $D$ descends to this quotient. Extend a basis of relation vectors by standard basis vectors. In the resulting quotient coordinates the images $p_x$ are short by Cramer's rule, and $p_x+p_y$ is determined by the sum and the two indices.

\par\medskip\noindent\textit{Step 3. A conditional binary quotient.}
For a subspace $V$ of a finite-dimensional binary vector space let $\pi_V$ denote passage to the quotient. Given a binary vector $Z$ with finite side information $J$, there is a subspace $W$ of dimension $O_\eta(H(Z\mid J))$ such that $U=\pi_W Z$ satisfies
\begin{equation}\label{eq:binary}
 H(U,U'\mid U+U',J,J')\le\eta H(U\mid J).
\end{equation}
We derive this conditional form from the theorem of Cohen and Zakharov \cite[Theorem~1.2]{CZ}.

Put $\epsilon=\eta/4$. By \cite{CZ}, for any binary random vector $R$ there exists $D$ of dimension at most $2L_\epsilon H(R)$ with
\[
 H(\pi_D R,\pi_D R'\mid\pi_D(R+R'))\le 2\epsilon H(R)
\]
where $L_\epsilon\ge1$ depends only on $\epsilon$. Put $c=\epsilon/L_\epsilon$ and choose $W$ maximizing $H(Z\mid J,\pi_WZ)-c\dim W$. Comparison with zero gives the dimension bound. For a subspace $V$ of the quotient, enlarging $W$ to the preimage of $V$ adds $\dim V$ dimensions and increases the conditional entropy term by $H(U\mid J,\pi_VU)$. Thus for every subspace $V$ of the quotient,
$H(U\mid J,\pi_VU)\le c\dim V$.

Draw $J$ once, then $m$ conditionally independent copies $R=(U_1,\ldots,U_m)$, and take a fresh independent copy $(J',R')$. Given $R+R'$, reveal both $D$-cosets and then $R$. This gives
\[
 mH(U,U'\mid U+U',J,J')\le H(R,R'\mid R+R')
 \le 2\epsilon H(R)+H(R\mid\pi_DR).
\]
The left inequality conditions on $J,J'$ and uses independence of the coordinate pairs once these indices are fixed. On the right, given the sum and the cosets, specifying $R$ also determines $R'$. Once $U_{<i}$ and $\pi_DR$ are given, $U_i$ is known modulo the projection $D_i$ on coordinate $i$ of those elements of $D$ vanishing at earlier coordinates. Hence
\[
 H(R\mid\pi_DR)\le H(J)+\sum_i H(U_i\mid J,\pi_{D_i} U_i)
             \le H(J)+c\dim D
\]
by rank-nullity. As $H(R)\le H(J)+mH(U\mid J)$ and $2\epsilon+2cL_\epsilon=\eta$, we obtain
\[
 mH(U,U'\mid U+U',J,J')\le\eta mH(U\mid J)+(1+\eta)H(J).
\]
Divide by $m$ and let $m\to\infty$ with the law of $(Z,J)$ fixed.

\par\medskip\noindent\textit{Step 4. Refining the components.}
As in the parity argument of \cite{GMT}, start with the partition $J$ above. Let $\Lambda$ be the additive subgroup of the rational coordinate space generated by the differences $p_x-p_y$ within parts. Translate each part into $\Lambda$ by subtracting one of its vectors and reduce modulo $2\Lambda$, obtaining a binary vector $Z$ for a uniform label.
As $\Lambda$ is free of finite rank, $\dim_{\mathbb F_2}\Lambda/2\Lambda=\mathrm{rank}\,\Lambda$. If this rank exceeds $C_\eta N$ for a large enough constant, the space $W$ in \eqref{eq:binary} is proper. Refine $J$ by the value of $U$. At least one part splits, as the differences generate $\Lambda$. Given $X+X'$ and the two old indices, $U+U'$ is known from the formal sum. Thus the extra cost in \eqref{eq:partition} is at most $\eta H(U\mid J)$. Indeed $H(U\mid J)$ is exactly the increase in the entropy of the part index. The costs telescope to at most $\eta N$, and the procedure ends since the number of parts increases.

Take the final partition for $i$ and use a basis of actual within-part vector differences for their rational span. Subtract a base vector in each part and express the result in this basis. The coordinates are short by Cramer's rule, as all matrices have polylogarithmic order and short entries. The values of the original evaluation on the basis give $z_*$. This preserves the formal sum property and proves the lemma.
\end{proof}

\section{Recovering ratios from shared parameters}\label{sec:ratio}

Return to a positive set $A$. A rational function is called short in this section if its numerator and denominator are integer polynomials of degrees and coefficient bit lengths at most $(\log n)^{O_\epsilon(1)}$, with denominator nonzero at the point of evaluation.

\begin{proposition}[Common parameters]\label{prop:params}
Fix $\epsilon>0$ and assume $SP\le n^{3-\epsilon}$. For sufficiently large $n$, there exist $a\in A$ and $A_0\subseteq A$, $|A_0|\ge n/2$, such that all numbers $b/a$ for $b\in A_0$ are values of short rational functions at one point of $\mathbb R^p$, with $p=O_\epsilon(\sqrt{\log n})$.
\end{proposition}

We use $x$ for an input and $y$ for an output. We first build formulas for the ratios $y/x$ with a shared list of parameters and a bounded number of additional parameters depending on $y$. To pass to a single list we choose one output $a$ and exploit the many representations of $ab$ as $cd$. In the proof below $B$ is a subset of $A$. We return to the logarithmic notation in Section~\ref{sec:energies}.

\begin{proof}
Write $K=S/n$.
\paragraph{Pruning.}
Set $\eta=\min(1/2000,\epsilon/200)$, use entropy to base $n$, and apply Lemma~\ref{lem:coordinates} with error $\eta^2$, writing $x=b_{i(x)}+L_x(z_*)$.
For independent uniform $X,X'$ on $A$ put
\[
 p_{ji}(s)=\Pr[(i(X),i(X'))=(j,i)\mid X+X'=s],\qquad
 U_i=\sum_{s\in A+A,j}p_{ji}(s).
\]
Thus $\sum_i U_i=S$. These quantities are kept fixed throughout the deletions below. For a label $y$ of class $i$, let
$f(y)=\mathbb E_X[-\log_n p_{i(X),i}(X+y)]$.
Since $\mathbb E_{X'} f(X')\le\eta^2$, we may discard the labels with $f(y)>\eta$ at a cost of at most $\eta n$.
For any random $Y$ supported on retained labels of one class $i$ and independent of $X$, the record $Q=(X+Y,i(X),i)$ satisfies
\[
             \mathsf H(Q)\le\log_n U_i+\eta.
\]
Indeed, writing $p(Q)=p_{i(X),i}(X+Y)$ and $\mu$ for the law of $Q$, Jensen gives
$\mathsf H(Q)-\mathbb E f(Y)=\mathbb E\log_n(p(Q)/\mu(Q))\le\log_n U_i$.

Continue deleting by either of two rules until neither applies.
Discard a whole nonempty current class $B_i$ if $U_i>Kn^\eta|B_i|$.
Remove a label if at least $n^{1-\eta}$ current partners give products
with fewer than $n^{2-2\eta}/P$ ordered representations in the current set.
Whole-class discards cost at most $n^{1-\eta}$ by the sum of $U_i$.
Individual removals cost at most as many, since each product is
charged fewer than $n^{2-2\eta}/P$ ordered pairs starting when its
count first falls below that threshold. Thus the remaining nonempty classes
and their union $B$ satisfy
\[
                |B|\ge(1-2\eta)n,\qquad U_i\le Kn^\eta |B_i|.
\]

\paragraph{Choosing the outputs.}
We want a set $C$ of outputs such that the inputs giving any one ratio come from classes of small total size. Start with $C$ any one $B_i$. For $\lambda>0$ let
$G_\lambda$ be the union of all $B_i$ meeting $\lambda^{-1}C$.
Whenever $|G_\lambda|>|C|n^{\epsilon/2}$ replace $C$ by $G_\lambda$.
After at most $2/\epsilon$ steps we have a set of $m$ outputs with
\begin{equation}\label{eq:outputs}
                     |G_\lambda|\le mn^{\epsilon/2}\quad(\lambda>0).
\end{equation}
Throughout, $y\in C$ has the form $\beta+M_y(z_*)$ with a common
offset and linear forms in the original $r$ variables.
Indeed retain $1/\lambda$ at each step as a parameter.
For each class in the replacement choose $x\in B_i$ with $y=\lambda x\in C$
before the replacement. All $w\in B_i$ have the new description
\[
              w=\beta/\lambda+(M_y/\lambda+L_w-L_x)(z_*).
\]
Use this rule on every class of the new union. For inputs in $B$
we keep the original descriptions, even on $C$.

\paragraph{Parameters shared by all outputs.}
Since the offsets disappear on taking differences, a repeated ratio gives a homogeneous linear equation. We select a few ratios whose equations reduce the dimension appreciably. Output forms may have coefficients depending on the retained growth parameters. For now these parameters are fixed at their actual values.

Put $k=\lceil\sqrt{\max(1,r)}\rceil$.
For each ratio $\lambda=y/x$ consider the system
\begin{equation}\label{eq:systems}
 (M_{y'}-M_y)(z)=\lambda (L_{x'}-L_x)(z),\quad
 y=\lambda x,\quad y'=\lambda x',\quad
 x,x'\in B_i,\quad y,y'\in C,
\end{equation}
taking all $i$ together. Starting from $\mathbb R^r$, intersect
with any such system lowering the dimension by at least $k$ until
none does. The resulting space $H$ contains $z_*$, uses at most $r/k$
additional ratios as parameters, and every system has rank less than
$k$ on $H$. Choose a matrix $U$ with $z=Uv$ parametrizing $H$ by its free coordinates. Put $p_x=L_x|_H$ for all $x\in A$. Let $V_\lambda\subset H^*$ be the span
of the input differences $p_{x'}-p_x$ from \eqref{eq:systems}.

\paragraph{Many independent input differences.}
If $\dim V_\lambda\ge2k$, choose $2k$ equations with independent input differences. Let $A_0,A_1:\mathbb R^{2k}\to H^*$ have those input and output differences as columns, respectively. Then $A_0$ is injective and $N=A_1-\lambda A_0$ has rank $h<k$. To recover $\lambda$ by a small determinant we will need two transversality conditions.

Choose $h$ vectors $v_i$ whose span $V$ meets each of $\ker N$ and $A_0^{-1}(\operatorname{im}N)$ trivially. At each step avoid the sum of the previous span with each of those two spaces. Both sums are proper, since the two original dimensions are $2k-h$ and at most $h$, respectively. A coordinate vector or a sum of two suffices. Indeed, if every coordinate vector lies in the union, add one exclusive to each subspace. Then $A_0V+A_1V=A_0V\oplus\operatorname{im} N$ has dimension $2h<2k$. Take a coordinate vector $e$ whose image under $A_0$ is outside it. Since $A_1e=\lambda A_0e+Ne$, its coefficient on $A_0e$ is $\lambda$. Writing $D$ for the matrix of the $v_i$, use any row set $J$ making the denominator nonzero to get
\[
       \lambda=\frac{\det[A_0D,A_1D,A_1e]_J}{\det[A_0D,A_1D,A_0e]_J}.
\]

\paragraph{Few independent input differences.}
We will store the values of some linear forms on $z_*$, choosing the forms to handle all the remaining ratios at once. With $X$ uniform on $A$, $Z=p_X$, choose a subspace $E\subseteq H^*$ maximizing
$h(E)-\eta\dim E/(2k)$, where $h(E)=\mathsf H(Z\mid Z\bmod E)$.
It suffices to consider spans of support differences lying in the
candidate space. Thus $\dim E\le 2k/\eta$ and when $\dim V\le 2k$,
\begin{equation}\label{eq:smallcost}
 \mathsf H(Z\bmod E\mid Z\bmod(E+V))=h(E+V)-h(E)\le\eta .
\end{equation}
Choose $z_E=Uv_E\in H$ agreeing with $z_*$ on $E$ with at most $\dim E$
nonzero free coordinates, since the free coordinate directions induce
evaluations spanning $E^*$. Retain the nonzero entries of $v_E$ as parameters.

\paragraph{Few input parts.}
Fix a remaining ratio $\lambda$ with $\dim V_\lambda<2k$.
For each $i$ partition $B_i\cap\lambda^{-1}C$ by $p_x\bmod E$.
If nonempty let $Y$ be uniform on one representative per part,
independently of $X$. The record $Q$ above determines
$p_X+p_Y$, hence $p_X\bmod(E+V_\lambda)$ since the $p_Y$ lie
in one translate of $V_\lambda$. Also $Q$ and $p_X\bmod E$
determine $Y$, because it represents its own part uniquely. Hence
\[
 \mathsf H(Y\mid Q)\le\mathsf H(p_X\bmod E\mid Q)
 \le\mathsf H(p_X\bmod E\mid p_X\bmod(E+V_\lambda))\le\eta
\]
by \eqref{eq:smallcost}.
As $Q,Y$ determine $X$, this implies
\[
 1+\mathsf H(Y)\le\mathsf H(Q)+\eta\le\log_n U_i+2\eta.
\]
There are at most $Kn^{-1+3\eta}|B_i|$ parts.

\paragraph{Parameters at one output.}
For each remaining $\lambda$ and distinct $x,x'$ in the same part,
$p_{x'}-p_x\in E$, so $x'-x=(L_{x'}-L_x)Uv_E$ is known.
Write $y=\lambda x$, $y'=\lambda x'$. In the free coordinates on $H$ form
\[
   \Gamma_{x,x';y,y'}=\frac{(M_{y'}-M_y)U}{(L_{x'}-L_x)Uv_E}.
\]
Write $\alpha=(x,x';y,y')$. The subscripts record original incidences. Evaluating $\Gamma_\alpha$ uses only the shared parameters, even if $\lambda$ was never selected. For each $\lambda$ with at least one such quadruple choose a representative $\alpha_\lambda$. Stack the rows $\Gamma_\alpha-\Gamma_{\alpha_\lambda}$ for all these ratios. Their common kernel contains the free coordinates of $z_*$. Choose pivots once and write $v=U'v'$ for this kernel, so $z=UU'v'$ parametrizes a space $H'\subseteq H$ with $z_*=UU'w_*$. Put $T_\lambda=\Gamma_{\alpha_\lambda}U'$ and $q_y=M_yUU'$. Then
\[
  T_\lambda w_*=\lambda\ne0,\qquad q_{y'}-q_y=(x'-x)T_\lambda .
\]
The $q_y$ are distinct by evaluation at $w_*$. The outputs of each nonsingleton part thus lie on one line with direction $T_\lambda$.

\paragraph{Assigning directions.}
For any set of at most $n$ distinct points in a real vector space
assign each point $u$ a subspace $J_u$ of dimension $O_\eta(1)$
so that on every line at most $n^\eta$ points miss its direction.
Indeed, put $L=\lfloor n^\eta\rfloor$ and take an integer $d>1/\eta$.
At each remaining point consider the common kernel of the differentials
there of all polynomials of degree at most $L$ vanishing on the
remaining set. Some kernel has dimension less than $d$. Otherwise
a generic linear map to $\mathbb R^d$ is surjective on every kernel.
A nonzero polynomial of least degree vanishing on the projected set
has degree at most $L$ since $\binom{L+d}{d}>n$ for large $n$. The differential of its pullback annihilates every kernel. Surjectivity then forces every first partial derivative of the original polynomial to vanish on the projected set. At least one is a nonzero polynomial of smaller degree, a contradiction. Assign the
small kernel to that point and remove it. Any line with more than
$L$ remaining points lies in the zero set of all polynomials used
at that step, proving the assertion.

Apply this to the $q_y$. For each $y\in C$ choose $v_y$ agreeing with $w_*$
on the forms in $J_{q_y}$, with only $O_\eta(1)$ nonzero coordinates, as for $v_E$.
Set $z_y=UU'v_y$. At outputs whose part has a companion
and whose assigned space contains the line direction,
\[
          \lambda=\frac{(M_{y'}-M_y)(z_y)}{(L_{x'}-L_x)(z_E)}=\Gamma_{x,x';y,y'}U'v_y.
\]
Thus all these pairs $(x,y)$ and those with $\dim V_\lambda\ge2k$
have short ratio formulas using one parameter list for each fixed
output. Including singletons there are at most $n^\eta$ failures
per part. For any ratio the total failures in $B\times C$ are at most
\[
       Kn^{-1+4\eta}|G_\lambda|
       \le Kmn^{-1+4\eta+\epsilon/2}
       =o(mn^{1-3\eta}/P)
\]
by \eqref{eq:outputs} and $KP\le n^{2-\epsilon}$. Indeed, the ratio of the middle expression to $mn^{1-3\eta}/P$ is at most $n^{7\eta-\epsilon/2}$, uniformly in $\lambda$. Call all pairs for which we obtained formulas good.

\paragraph{One reference label.}
For $ab=cd$ with $a\in C$ and $b,c,d\in B$, require good pairs
$(c,a)$ and $(d,a)$. Fixing $b,d$ determines the first ratio
$a/c=d/b$. Fixing $b,c$ determines $a/d=c/b$, so the total failures are
$o(mn^{3-3\eta}/P)$. All but at most $mn^{1-\eta}$ choices of
$(a,b)$ have at least $n^{2-2\eta}/P$ representations by pruning.
Hence some $a$ admits a successful representation for all but $o(n)$
labels $b\in B$, giving $b/a=1/((a/c)(a/d))$ on one parameter list.

Indeed, dividing the failures by $n^{2-2\eta}/P$ leaves $o(mn^{1-\eta})$ bad popular pairs. Average over $a$. Retaining the entries of $v_a$ alone among the output-specific parameters now describes more than $n/2$ labels up to rescaling.

\paragraph{Size of the formulas.}
All pivots, choices of pairs and choices of coordinate positions are fixed at the original data. In particular even if the subspaces $E$ and $J_{q_y}$ have arbitrary real coefficients, only the selected free coordinate values enter the formulas. The polynomials assigning directions are never used as coefficients. The parameter count is
$O_\epsilon(1)+r/k+O_\eta(k)$. For $H$ we stack all selected systems in the original variables and solve once by Cramer's rule on at most $r$ independent rows. For $H'$ we do the same in the free coordinates of $H$.
All formulas therefore use $O_\epsilon(1)$ successive layers, each allowing sums and products of polylogarithmically many terms, divisions and determinants of polylogarithmic order. 
Clearing denominators separately within each formula or determinant by the product of its polylogarithmically many denominators
at each stage preserves polylogarithmic degrees and coefficient
bit lengths by the determinant expansion and submultiplicativity
of the coefficient $\ell^1$ norm. More explicitly, given a $t$ by $t$ matrix of rational functions with degrees and log coefficient norms at most $B_0$ for each numerator and denominator, multiply the matrix by the product of its $t^2$ denominators. Taking the determinant and dividing by the $t$th power of that product gives degrees at most $t^3B_0$ and log coefficient norms at most $t^3B_0+\log(t!)$.
\end{proof}

\section{Sampling the parameters}\label{sec:sample}

We need a bound on the joint degree of all the sampled parameters. The following argument makes the dependence on the number of variables explicit.

\begin{lemma}[Sign sampling]\label{lem:sample} Let $p=O_\epsilon(\sqrt{\log n})$. Suppose at most $n^{O(1)}$ prescribed signs, including zeros, of integer polynomials in $p$ variables are attained simultaneously at a real point. Assume degrees at most $d\ge2$ and coefficient bit lengths at most $b$, with $d,b$ polylogarithmic in $n$. Then the signs are attained at a point in a real number field of degree at most $(2d+1)^{p+2}=n^{o(1)}$, with all nonzero coordinates controlled.
\end{lemma}
\begin{proof}

Drop identically zero polynomials. Orient each strict sign positively. Homogenize in $x=(x_0,\ldots,x_p)$, giving $E_i=0$ and $Q_j>0$. Add $x_0$ and $1-\|x\|^2$ to the $Q_j$. A sufficiently small positive scaling of a feasible lift satisfies these conditions.
Write $z=(x,y)$ with coordinates $z_1,\ldots,z_m$, where $m=p+2$ and $z_m=y$. Put $L=2d+1$. The $C^1$ function
\[
 F(z)=\sum_i E_i(x)^2+\sum_j\max(0,y-Q_j(x))^2
\]
vanishes at a point of $[-2,2]^m$ with $y=c>0$. On this box minimize $F-ty+t^2\sum_i z_i^{L+1}/(L+1)$. Along a sequence $t\downarrow0$ take a limit $z_*$ of minimizers. At a minimizer $F(z)\le t(y-c)+O(t^2)$. Thus $F(z_*)=0$ and $y_*\ge c$, hence $\|x_*\|<1$ and $0<y_*\le x_{*,0}<1$. The minimizers are eventually interior. Pass to a fixed set of positive brackets, writing $G$ for $F$ with those squares kept and the other brackets dropped. Stationarity gives
\[
        z_i^L=\mathbf1_{i=m}t^{-1}-t^{-2}\partial_iG(z).
\]
Consider the column $v(z)$ of the $L^m$ monomials with each exponent below $L$. For any integral linear form $\ell$ we have $\ell(z)v(z)=M(t^{-1})v(z)$ with integer polynomial entries. Reduce the first excessive exponent by the stationarity equation, in a fixed variable order. Since $\deg\partial_iG\le2d-1<L$, the total $z$-degree decreases at every step and the initial degree is at most $mL$. The fixed active set and reduction order give a single matrix polynomial along this subsequence. Its entries have coefficient norms at most $\|\ell\|_1(1+\max_i\|\partial_i G\|_1)^{mL}$.

Since $v$ includes $1$, $\det(ZI-M(t^{-1}))$ vanishes at $Z=\ell(z)$ along the sequence. Divide by the highest power of $t^{-1}$ occurring in the determinant and pass to the limit. Its leading coefficient in $t^{-1}$ is a nonzero integer polynomial in $Z$ of degree at most $L^m=n^{o(1)}$ vanishing at $\ell(z_*)$. The leading coefficient here refers to the power of $t^{-1}$, so the argument remains valid if the degree in $Z$ drops.

Using coordinate forms shows that $z_*$ is algebraic. For these forms the log of each polynomial's coefficient norm is $n^{o(1)}$. Indeed $\log(1+\max_i\|\partial_iG\|_1)$ is polylogarithmic by the number of input polynomials and the bound $(d+1)^m$ on their monomial counts. Now apply the entry estimate and expand the determinant of order $L^m$. Its leading coefficient in $Z$ after taking the limit clears the denominator of the corresponding coordinate, by the monic equation for that multiple. The elementary polynomial root bound controls all conjugates from above. The norm argument of Section~\ref{sec:prime} then gives the lower bound once the joint degree is known.

Choose an integral linear form separating the conjugate tuples of $z_*$, which is possible by avoiding finitely many proper hyperplanes. Its value generates the joint field, so that field has degree at most $L^m$. Dividing the first $p$ affine coordinates $x_{*,i}$, $1\le i\le p$, by $x_{*,0}>0$ gives the desired realization.

\end{proof}

\begin{proof}[Proof of Proposition~\ref{lem:model}]
Use the rational functions of Proposition~\ref{prop:params}.
Prescribe the signs of denominators and the signs expressing positivity, distinctness and all pair-sum and pair-product comparisons for the rescaled labels, clearing denominators. These polynomially many conditions have polylogarithmic degrees and coefficient bit lengths, by Section~\ref{sec:ratio}. They hold at the actual parameters. Only the final formulas are sampled. The auxiliary matrices need not retain their ranks. In the realization supplied by Lemma~\ref{lem:sample}, every nonzero numerator and denominator is controlled. For a polynomial of degree $d$ one can clear denominators by the $d$th power of the product of the parameter denominators, and the triangle inequality bounds its conjugates using its coefficient norm. The norm argument handles reciprocals. The resulting positive labels form the required model. The common rescaling by $1/a$ preserves every sum equality and product equality in both directions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
Apply the reduction in Section~\ref{sec:intro} with Proposition~\ref{lem:model}. For the resulting controlled set, choose $F=n^{o(1)}$ in Theorem~\ref{thm:finite}. Both $120\log F$ and $24\sqrt{\log n\log F}$ are $o(\log n)$, so the asserted inequality follows.
\end{proof}

\clearpage
\section{A refinement using common shifts}\label{sec:energies}
We now turn to Theorem~\ref{thm:strong}. In \eqref{eq:mass} we used all triples $(x,y,z)$ and estimated the collision count by $\sum r^3$. We will restrict $(x,y)$ to a symmetric graph $G\subseteq B^2$. A restriction has two effects. It reduces the number of triples available to start the argument, but a collision now requires two pairs of $G$ differing by a common shift. We will quantify the second effect.

The proof has two components. Sections~\ref{sec:energies}--\ref{sec:pairs} convert collisions into equalities of three-term sums satisfying two restrictions. The result is \eqref{eq:basic}, an upper bound for the saving $\sigma$ in the collision count, in terms of $S$, $P$ and the density of $G$. Proposition~\ref{prop:inc} is a general matrix inequality. Applied to the incidence matrix of shifts, it gives a lower bound for the same saving. Section~\ref{sec:finish} combines the two estimates.

By the reduction in Section~\ref{sec:intro}, assume again that $A$ is positive and controlled. Write $B=\log A$ and
\[
       S=n^s=n^{1+\alpha},\qquad P=n^{1+\beta},\qquad
       p_C(u)=|C\cap(u-C)|,\qquad r_C(t)=|C\cap(C+t)|.
\]
Subsets considered below retain the same parameters $n,S,P$. For the current set $B$ write $r=r_B$. We use \eqref{eq:test} for arbitrary nonempty subsets of $B$ or $B-B$, with an enlarged $F=n^{o(1)}$ as explained at the end of Section~\ref{sec:prime}. In particular a fraction at least $1/H$ of cross pairs from two sets of sizes $k,k'$ satisfy $r(x-y)\le HS/\min(k,k')$. Here $H=F^6$ is a single uniform bound, valid also after deleting labels, since the multiplicities only decrease.

\paragraph{Losses.}
In inequalities between exponents in the rest of the paper we suppress additive $o(1)$ terms, except when comparing the small losses in the selections below. A level at $n^v$ uses the fixed dyadic grid, so $v$ may depend on $n$. A logarithmic share means a fraction at least an inverse power of $\log n$, and a subpower share means a fraction at least $n^{-o(1)}$. In particular, for $C\subseteq B$ and $r_C(t)\ge n^u$ on $D$, \eqref{eq:transfer} gives
\[
       \sum_{t\in D}r_C(t)^2
        \le H\sum_{q:\,r(q)\le Hn^{s-u}}r_C(q)^2 .
\]
Equations \eqref{eq:cube} and \eqref{eq:T} yield
\[
 \sum_t r(t)^3\lesssim n^{2+s},\qquad
 T:=|\{(a,y,z,x,c,d)\in B^6:a+y+z=x+c+d\}|\lesssim n^{3+s}.
\]

\paragraph{Making sums popular.}
Choose $\tau=\tau_n\to0$ so slowly that $\log H+\log\log n=o(\tau\log n)$. In particular $H=n^{o(\tau)}$ and $n^{-\tau/4}/\tau\to0$. Delete a label if it has at least $n^{1-\tau/2}$ current partners for which the sum has fewer than $n^{1-\beta-\tau}$ current representations. Each sum is charged fewer than $n^{1-\beta-\tau}$ ordered pairs in total, starting when it first falls below that threshold. Thus we delete at most $n^{1-\tau/2}$ labels. Keep the name $B$ for the remaining set, of size $(1-o(1))n$, and recompute $r=r_B$. Write $p_C$ for the sum multiplicity in $C$, and call a sum popular if $p_B\ge n^{1-\beta-\tau}$.

\subsection{A first bound for every level}
For a level $V$ at $n^v$ of $r_C$ with $C\subseteq B$, put
\[
 G=\{(X,Y)\in C^2:X-Y\in V\},\qquad |G|=n^{2-b}.
\]
Let $m(S_1,S_2)$ count $(X,Y,Z)\in G\times B$ with $X+Z=S_1,Y+Z=S_2$. Two such triples differ by shifts $t,t,-t$, so
\begin{equation}\label{eq:K}
 K_G:=\sum m(S_1,S_2)^2\le\sum_t r(t)^3\lesssim n^{2+s}.
\end{equation}
Both sums are popular for $\gg n^{3-b}$ triples, since at most $2n^{1-\tau/2}$ choices of $Z$ fail for each $(X,Y)$. Cauchy--Schwarz gives $\gtrsim n^{4-s-2b}$ distinct popular pairs. For each take all representations
\[
             c+d=S_1,\qquad y+z=S_2,\qquad a-x=S_1-S_2,\quad (a,x)\in G.
\]
Each sextuple determines $S_1,S_2$, and $a+y+z=x+c+d$. Thus
\begin{equation}\label{eq:alllevels}
 n^{3+s}\gtrsim T\gtrsim n^{6-s-2b-2\beta+v},\qquad
             v-2b\le 2\alpha+2\beta-1.
\end{equation}

\section{Two restrictions on the same sextuple}\label{sec:marked}
We select $G$ so the expansion above gives many sextuples with a bound on $r(a-c)$. This will let us use the sparsity of $G$ once more.

\paragraph{Selecting the level.}
First form $W$ by dropping from $B$ the exceptional rows of all the following incidence matrices. For each level $U$ of $r$ at $n^u$ with $|U|=n^\ell$, drop any $X$ with more than $n^{\ell+u-1}(\log n)^3$ choices of $t\in U$ satisfying $X-t\in B$. The total number of incidences for this level is at most $2n^{\ell+u}$. Summing the deletion bound over $O(\log n)$ levels gives $|W|=(1-o(1))n$.

For any such $W$ let $v_0$ be the least exponent of a level of $r_W$ carrying squared mass at least $n^{3-\beta-\tau}$. Such a level exists by $\sum r_W^2\ge |W|^4/P$. We have
\begin{equation}\label{eq:best}
  2v_0\le s+O(\tau),\qquad
 \sum_{r_W(t)>n^{s-v_0+2\tau}} r_W(t)^2\le n^{3-\beta-\tau/2}.
\end{equation}
Indeed any family of multiplicities at least $n^h$ carrying mass at least $n^{3-\beta-\tau/2}$ transfers by \eqref{eq:transfer} to a level meeting the selection threshold, of exponent at most $s-h+o(\tau)$. Apply this to a level of maximum squared mass and to the indicated tail.

Call $(X,Z)\in W^2$ good if $p_W(X+Z)\ge n^{1-\beta-\tau/4}$ and at least half its representations $c+d=X+Z$ in $W$ have $r_W(X-c)\le n^{s-v_0+2\tau}$. At most $O(n^{2-\tau/4})$ pairs fail. For the first test multiply its threshold by $P$. For the second divide the tail bound in \eqref{eq:best} by half the first threshold, since $X-c=d-Z$.

Drop the $X$ with fewer than $n/2$ good choices of $Z$, obtaining $W'$. Recompute the least exponent $v$ on $W'$. If $v>v_0+\tau$, restart with $W'$ as $W$. There are at most $1/\tau$ restarts and the total number removed is $o(n)$. Use the resulting level $V$ of $r_{W'}$ and its $G,b$ as in Section~\ref{sec:energies}. Write $K_G=n^{2+s-\sigma}$. Thus
\begin{equation}\label{eq:limits}
 v-b\ge 1-\beta,\quad 2v\le s,\quad 0\le 2b\le \alpha+2\beta-1,\quad \sigma\ge0.
\end{equation}
Indeed, the first inequality follows by comparing $n^v|G|$ with the squared mass threshold. The third follows from the first two. At termination $v\le v_0+\tau$, so the good representations in $W$ obey $r_W(X-c)\le n^{s-v+3\tau}$. We continue to use the two sets $W'\subseteq W$ separately.

\paragraph{Two independent choices at $X$.}
There are $\asymp n^{2-b+v}$ choices of $(X,Y),(a,x)\in G$ with $X-Y=a-x$. Apply \eqref{eq:test} to $X,a$ in each $W'\cap(W'+q)$ for $q\in V$ to retain $\gtrsim n^{2-b+v}$ with $r(a-X)\lesssim n^{s-v}$. Keep only $X$ with at least half the average number of choices. This retains at least half the choices in total. At fixed $X$ each $a$ occurs at most $r(a-X)$ times since $x-Y=a-X$.

Independently, for every good $Z$ at this $X$, take all allowed $c,d$ with $c+d=X+Z$ and weight $1/p_W(X+Z)$. This gives total weight at least $n/4$. Each $c$ has weight at most $r_W(X-c)n^{-1+\beta+\tau/4}$. Thus after normalizing the two choices separately at each fixed $X$, the largest atoms of the laws of $a$ and $c$ are at most
\[
    n^{-(1-b+2v-s)+o(1)},\qquad n^{-(2-\beta+v-s)+o(1)}
\]
respectively. The first exponent in parentheses is at least the second by \eqref{eq:limits}. Apply \eqref{eq:test} across these laws to retain a fraction $n^{-o(\tau)}$ with
\begin{equation}\label{eq:small}
              r(a-c)\lesssim n^{2\alpha+\beta-v}.
\end{equation}
Indeed any finite law with atoms at most $1/k$ is a mixture of uniform laws on $k$ labels. At an extreme point of the capped probability simplex at most one coordinate is strictly between $0$ and $1/k$, hence none. Take $k$ to be the integer part of the reciprocal of the larger maximum atom. The $O(\tau)$ losses enter the threshold in \eqref{eq:small}, while the retained fraction is uniform. For each first choice we may discard $Z$ with $Y+Z$ unpopular, losing at most $O(n^{-\tau/2})$ of the original weight, since each $Z$ weighs at most one.

\paragraph{Removing $X,Y,Z$.}
Use the same two sums as before. For popular $S_2$ and $p_W(S_1)\ge n^{1-\beta-\tau/4}$ let $\nu(S_1,S_2)$ count representations $a-x=S_1-S_2$ in $G$ and $c+d=S_1$ in $W$ satisfying \eqref{eq:small}, divided by $p_W(S_1)$. Use a single threshold $n^{2\alpha+\beta-v+O(\tau)}$ large enough for every preceding test at $X$. Set $\nu=0$ otherwise. For fixed $S_1,S_2$ there are at most $2n^v$ choices of $(a,x)$ and the normalized weight of all choices of $(c,d)$ is at most one. Thus $\nu(S_1,S_2)\le 2n^v$. Every fixed $(X,Y,Z)$ contributes at most $\nu(S_1,S_2)$ to the weight retained above. Hence $\sum m\nu\gtrsim n^{3-b+v}$. Therefore
\[
 \sum \nu\ge \frac{(\sum m\nu)^2}{2n^v K_G}\gtrsim n^{4-s-2b+v+\sigma}.
\]
Each resulting sextuple determines the two sums uniquely. Restoring the factor $p_W(S_1)$ and taking all $y+z=S_2$ in $B$ gives $\gtrsim n^{3+s-D}$ solutions to $a+y+z=x+c+d$ with $(a,x)\in G$ and \eqref{eq:small}, where
\begin{equation}\label{eq:D}
                  D=2\alpha+2\beta-1+2b-v-\sigma .
\end{equation}

\section{Pairing restricted triples}\label{sec:pairs}
The prior count keeps both a sparse pair condition $(a,x)\in G$ and an upper bound on $r(a-c)$. We now exploit both. In the equality $a+y+z=x+c+d$, the value $x+c-a$ is determined by $y+z-d$. We first bound the energy of the restricted expression $x+c-a$, then combine the two expressions by Cauchy--Schwarz.

\subsection{Two ways to regroup a pair}
Fix any symmetric $G\subseteq B^2$ of $n^{2-b}$ pairs, put $P_0=3+s$, and take any set of distinct ordered triples
\[
   (a,x,c)\in B^3,\qquad (a,x)\in G,\qquad r(a-c)\lesssim n^h .
\]
Write $k=h-\alpha$, which need not be positive. Group them by $F=x+c-a$. On any nonempty level of the triple counts $w_F$, write
\[
    w_F\asymp n^{s+j},\qquad \sum_{\text{level}} w_F^2=n^{P_0-E}.
\]
Thus $E\ge0$ by the bound on $T$. There are $\asymp n^{3-j-E}$ triples on the level, at most $n^{3-b}$. At fixed $F$ each $x$ occurs $\lesssim n^h$ times since $a-c=x-F$. In particular
\begin{equation}\label{eq:start}
                            b-E\le j\le k .
\end{equation}

Pair two triples at the same $F$ on this level. Each normalized $x$ atom has mass $\lesssim n^{h-s-j}$, so \eqref{eq:test} retains $\gtrsim n^{P_0-E}$ pairs with
\begin{equation}\label{eq:copies}
         x+c+a'=a+x'+c',\qquad r(x-x')\lesssim n^{h-j}.
\end{equation}
We use all such pairs, symmetrically in the two copies. Regroup the equality as
\[
                     F_1=a+x'-x=c+a'-c'.
\]
The regrouping is injective, since the new two triples together give all six entries of the original pair. The left triple $(x,a,x')$ has the same type of restrictions with parameters $b,k-j$. Let $A_{F_1}$ count all such left triples and put $\sum A_{F_1}^2=n^{P_0-e}$. The unrestricted right triples have squared mass $T$. Cauchy--Schwarz gives $e\le2E$.

\paragraph{The right triples.}
We need one more level, now for $(c',c,a')$. Take a dyadic class $G_1$ of pairs $(c,c')$ according to their number of occurrences in \eqref{eq:copies}, keeping a logarithmic share of the total. This class is symmetric since we kept both orders of every pair of triples. Write $|G_1|=n^{2-b_1}$. Make a list $\mathcal L$ of all right triples with $(c,c')\in G_1$ and $r(a'-c')\lesssim n^h$. These have parameters $b_1,k$. Use $j_1,E_1$ to denote their level parameters at $F_1$.

We claim that some level satisfies
\begin{equation}\label{eq:list}
 j_1\ge b-E,\qquad E_1\le 2E-e,\qquad
                 2(j_1+E_1)\le b_1+k-j+E .
\end{equation}
Pigeonhole the two levels containing $(c',c,a')$ and $(c,c',a)$ simultaneously, the latter with the copies interchanged. Keep $\gtrsim n^{P_0-E}$ occurrences. The selected occurrences need not be symmetric. In each orientation, however, the regrouping is injective and uses the same family of left triples. Either level satisfies the first inequality since there are at most $n^{3-b}$ left triples, and the second by Cauchy--Schwarz against their squared mass $n^{P_0-e}$.

Let $m_{cc'}$ count retained occurrences at $(c,c')$. Write $\ell_+(c,c')$ and $\ell_-(c',c)$ for the numbers of choices of $a'$ and $a$ in the respective levels, and $L_+,L_-$ for the total sizes of the levels. By the choice of $G_1$, and since fixing $c,c',a,a'$ determines $x-x'$, we have
\[
 m_{cc'}\lesssim\min\{n^{P_0-E-2+b_1},\ n^{h-j}\ell_+(c,c')\ell_-(c',c)\}.
\]
Take the geometric mean and sum by Cauchy--Schwarz to get
\[
     n^{P_0-E}\lesssim n^{(P_0-E-2+b_1+h-j)/2}\sqrt{L_+ L_-}.
\]
The larger level has size $\asymp n^{3-j_1-E_1}$, giving the last inequality in \eqref{eq:list}.

\subsection{Two operations on inequalities}
Use a row $(A,B,C,H)$ of nonnegative coefficients to mean
\[
                      A b+B j\le C k+H E
\]
on every level of every restricted family. Here the letter $B$ in a row denotes a coefficient. Nonnegative combinations preserve validity. There are two transformations.

Apply a valid row $X=(A,B,C,H)$ to a level carrying a logarithmic share of the squared mass on the left, where the parameters are $b,k-j,e$. By \eqref{eq:start} we obtain
\[
              (A+B)b\le C(k-j)+(H+B)e.
\]
Since $e\le2E$, this proves the row
$\mathcal P(X)=(A+B,C,C,2(H+B))$.

Apply $X$ on the right to the level from \eqref{eq:list}. Substituting the lower bounds on $b_1,j_1$ gives
\[
 (2A+B)b+Aj\le(A+C)k+(3A+B)E+(H-2A)E_1.
\]
When $u=H-2A=0$, this gives the row $\mathcal R(X)=(2A+B,A,A+C,3A+B)$. When $u>0$, use $E_1\le2E-e$ and bound $e$ below by the left inequality from any valid $Y=(A',B',C',H')$ with $H'+B'>0$. This gives
\[
 \mathcal R(X,Y)=(2A+B,A,A+C,3A+B+2u)
          +\frac{u}{H'+B'}(A'+B',C',C',0).
\]

\paragraph{Three iterations.}
Write $g(X)=H-2A$ for the gap of a row and, when $A>0$, put
$\bar g(X)=g(X)/A$. For $g(U)>0>g(V)$ set
\[
         [U,V]= -g(V)U+g(U)V.
\]
This is a positive combination with gap zero. In particular $\mathcal R([U,V])$
is valid.

Start with $Y_0=\mathcal R(\mathcal P(0,1,1,0))=(3,1,2,4)$, using $j\le k$.
Given $Y=Y_i$, form
\[
  T=\mathcal R(\mathcal P Y,Y),\quad
  U=\mathcal R(\mathcal P^3Y,Y),\quad
  V=\mathcal R(\mathcal P^2 T,Y),\quad
  Y_{i+1}=\mathcal R([U,V])
\]
for $i=0,1,2$. For $Y_i=(A,B,C,H)$ let
$\xi_i=(A+B-C)/(H+B)$ and $\zeta_i=C/(H+B)$.
The table records the signs of the gaps and the coefficients we need.
Entries are within $10^{-6}$ of the exact rationals obtained by substitution.
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}crrrrrrr@{}}
$i$ & $\bar g(\mathcal PY)$ & $\bar g(\mathcal P^3Y)$ & $\bar g(\mathcal P^2T)$
 & $\bar g(U)$ & $\bar g(V)$ & $\xi_i$ & $\zeta_i$ \\ \hline
0 & 0.500000 & 4.500000 & 2.517241 & 0.094017 & $-0.066453$ & 0.400000 & 0.400000 \\
1 & 0.576167 & 4.883736 & 2.619571 & 0.157720 & $-0.026484$ & 0.434430 & 0.341917 \\
2 & 0.581490 & 4.910829 & 2.626751 & 0.162193 & $-0.023681$ & 0.436473 & 0.338274 \\
3 & & & & & & 0.436588 & 0.338063 \\ \hline
\end{tabular}
\end{center}
For the last row write $\xi=\xi_3$, $\zeta=\zeta_3$. Thus
\[
                  \xi>0.43658,\qquad \xi/2+\zeta<0.56 .
\]

\paragraph{Applying the row.}
Return to \eqref{eq:D} and take the set of distinct triples $(a,x,c)$ obtained by projecting the sextuples, counting each triple once. If $u_F$ is the unrestricted number of representations of $F$ as $y+z-d$, then
\[
 n^{P_0-D}\lesssim \sum_F w_F u_F
       \le \left(\sum_F w_F^2\right)^{1/2}T^{1/2}.
\]
A level carrying a logarithmic share of the first squared mass thus has $E\le2D$. Put
$R_0=\alpha+2\beta-1$ and $z=R_0/2-b$. Both are nonnegative by \eqref{eq:limits}. Using $v\ge1-\beta+b$ we obtain
\[
 k=\alpha+\beta-v\le R_0-b,\qquad
 D+\sigma\le 2\alpha+3\beta-2+b.
\]
The final row with $j\ge b-E$ gives $E\ge(\xi+\zeta)b-\zeta k$. Therefore
\[
 D\ge \xi R_0/4-(\xi/2+\zeta)z
     \ge (\xi/4) R_0-0.56z .
\]
In particular
\begin{equation}\label{eq:basic}
 2\alpha+3\beta-2+(1/2-\xi/4) R_0\ge\sigma+0.44z .
\end{equation}
\section{An incidence estimate for common shifts}\label{sec:inc}
We need to control the concentration of common neighbors on specified pairs. The following argument is independent of the particular graph chosen in Section~\ref{sec:marked}. We will use the symmetry between rows and columns to keep a prescribed set of rectangles through a deletion.

Let $I$ be a nonzero zero-one matrix with polynomially many rows and columns,
$w\lesssim n^i$ ones, and row and column degrees $\lesssim n^d,n^u$
respectively, with $i,d,u$ bounded. Set
\[
 M=II^\top,\qquad N=I^\top I,\qquad L=d+u,\qquad \mu=L-s .
\]
Assume that in every nonempty set of $m$ rows at least $\gtrsim m^2$
ordered pairs have codegree $M_{xy}\lesssim n^s/m$, and similarly for
columns with $N$. This property holds by \eqref{eq:test} when the indices
lie in $B$ or $B-B$ and the codegrees are bounded by the corresponding
difference multiplicities. It is inherited on deleting rows, columns or ones. In sums over a set of pairs such as $\sum_W M_{yz}$, all pairs are ordered, including the diagonal when present.

\begin{proposition}\label{prop:inc}
Suppose $I$ has the preceding properties. For a nonempty symmetric subset $W$ of a level $n^p\le M_{yz}<2n^p$ put
\[
     a=d-p,\qquad \sum_{(y,z)\in W} M_{yz}=n^{i+u-\eta}.
\]
Then $4368a+7072\eta\ge2701\mu$ up to $o(1)$.
\end{proposition}

The main estimate is a localized $5/2$ moment bound after a deletion.
We use it on the transpose to control pairs whose first row belongs to a specified set. This makes it possible to estimate the two factors in a Cauchy--Schwarz inequality separately. One counts three rows that meet in two columns. The other counts six-step walks with one pair of rows prescribed.

\subsection{Neighborhoods and walks}

\paragraph{Moments.}
For any row set $C$ and column neighborhoods $C_t$,
\begin{equation}\label{eq:3}
                \sum_t |C\cap C_t|^3\lesssim n^s |C|^2 .
\end{equation}
On a level $|C\cap C_t|\asymp m$, select $\gtrsim m^2$ ordered pairs
per column each occurring in $\lesssim n^s/m$ columns, using the row
property. Sum over levels. The transpose gives the analogous bound.
Taking $C$ to be a column neighborhood and summing gives
\begin{equation}\label{eq:rows}
           \sum_{t,t'}N_{tt'}^3\lesssim n^s\sum_t|C_t|^2
                      \lesssim n^{i+u+s}.
\end{equation}

\paragraph{Six-step walks.}
We claim
\begin{equation}\label{eq:walk}
    \operatorname{tr}M^3=\|MI\|_F^2\lesssim n^{i+L+s},
\end{equation}
where $\|\cdot\|_F^2$ sums the squares of the entries.
For a level $Q$ of $M$ at $n^q$ let $M_Q$ agree with $M$ there
and vanish elsewhere. Fix $\omega>0$ and choose $Q$ maximizing
$n^{-q\omega}\|M_Q I\|_F$.

Suppose $\|M_QI\|_F^2>n^{i+L+s+2\omega}$. The entries of $M_QI$
have total $\lesssim n^{i+L}$,
by counting three-edge walks from the middle edge. Thus entries above
$n^{s+\omega}$ carry at least half the squared mass. Each such entry
$\sum_{x\in C_t}(M_Q)_{zx}$ has at least $n^{s+\omega-q}/2$
summands of comparable size. By the row property
on their indices, we may keep a subpower fraction of the squares on
pairs $x,y$ with $M_{xy}\lesssim n^{q-\omega}$. Each pair occurs
in $M_{xy}$ columns. Taking one common level $Q'$ at
$q'\le q-\omega+o(1)$ and dropping one restriction to $Q$ gives
\[
 \|M_Q I\|_F^2\lesssim\sum_{z,x,y}(M_Q)_{zx}(M_{Q'})_{xy}M_{yz}
     =\langle M_Q I,M_{Q'} I\rangle_F.
\]
Cauchy--Schwarz contradicts
$\|M_{Q'}I\|_F\le n^{-\omega^2+o(1)}\|M_Q I\|_F$.
Hence $\|MI\|_F^2\lesssim n^{i+L+s+2\omega+2d\omega}$
by the triangle inequality. Let $\omega\downarrow0$.

\subsection{A moment after deletion}
Let $W$ be any nonempty symmetric subset of a level
$n^p\le M_{yz}<2n^p$, and put $a=d-p$. We first allow any positive integer
$K\gtrsim n^{u-\eta}$, with $\eta$ a parameter.
Select columns $T$ carrying $w_T\lesssim n^{i-\lambda}$ ones, with
$\lambda\ge0$. In each selected column repeatedly remove vertices
with fewer than $K$ neighbors in $W$ among those remaining.
This loses at most $2w_T(K-1)$ ordered pairs over the selected columns.
Write $I^\circ$ for the resulting matrix with columns $E_t$ and
Gram matrices $M^\circ,N^\circ$. The counting bounds below also hold if
other columns outside $T$ are thinned arbitrarily, and one may take
any smaller set of first columns in $T$ with its own bound on $w_T$.

Each $y\in E_t$ with $t\in T$ chooses $K$ such neighbors $x\in E_t$.
For any nonempty set $V$ of column pairs with $t\in T$ and $m\le N^\circ_{tt'}<2m$,
let $D_{xtt'}$ consist of the $y\in E_t\cap E_{t'}$ choosing $x$ at $t$.
At fixed $(t,t')\in V$, we have $\sum_x |D_{xtt'}|=K N^\circ_{tt'}$.
By Cauchy--Schwarz over $x\in E_t$,
\begin{equation}\label{eq:J}
 J:=\sum_{(t,t')\in V,x}|D_{xtt'}|^2
      \gtrsim n^{-u}K^2|V|m^2\gtrsim n^{u-2\eta}|V|m^2 .
\end{equation}

Let $F(x,y,z)$ count common columns in $T$ in the remaining matrix, and set
\[
H_Q=\sum_{x,(y,z)\in Q}F(x,y,z)^2,\qquad
Z_Q=\sum_{x,(y,z)\in Q} M_{xy} M_{xz} M^\circ_{yz}.
\]
There is a full level $Q$ of $M^\circ$ at $n^q$ with
\begin{equation}\label{eq:pairCS}
 J^2\lesssim H_Q n^{q-2p}Z_Q,
 \qquad n^q\lesssim n^{s+\eta}/m .
\end{equation}
Indeed a level dominating $J$ has
$|D_{xtt'}|\gtrsim J/(K|V|m)\gtrsim n^{-\eta}m$.
Apply the row property inside each such set, then choose $Q$
to keep a subpower fraction of $J$ on pairs $y,z$ with the required bound.
Each $x,y,z$ permits at most $F(x,y,z) M^\circ_{yz}$ choices of $t,t'$,
and both $(x,y),(x,z)$ lie in $W$. Apply Cauchy--Schwarz, using
$(M^\circ_{yz})^2\le 2n^{q-2p}M_{xy}M_{xz}M^\circ_{yz}$ on these triples.

Since $Z_Q\le\operatorname{tr} M^3$ and
\[
 H_Q\le\sum_{t,t'\in T}(N^\circ_{tt'})^3
   \lesssim n^s\sum_{t\in T}|E_t|^2\lesssim n^{i+u+s-\lambda},
\]
\eqref{eq:J}, \eqref{eq:pairCS} and \eqref{eq:walk} imply
\begin{equation}\label{eq:mom}
 |V|^2m^5\lesssim n^{2i+u+2s+L_0-\lambda},\qquad L_0=2a+5\eta-\mu.
\end{equation}

\subsection{Preserving rectangles}
From now on define $\eta$ by $\sum_W M_{yz}=n^{i+u-\eta}$.
Here the ordered pairs in $W$ need not occur in both directions.
We will apply deletion to a symmetric level on the opposite side.
We first prove, for any ordered subset $W$ of a level with first rows
in a set $D$ carrying $w_D\lesssim n^{i-\delta}$ ones, $\delta\ge0$,
\begin{equation}\label{eq:rev}
                       11a+7\eta\ge6\mu+6\delta .
\end{equation}
Apply the column property to the common columns of each pair in $W$.
Some level of $N$ at $n^{u-b}$, with $b\ge\mu-a$, gives
$R\gtrsim\sum_W M_{yz}^2\asymp n^{i+u+p-\eta}$ rectangles with rows
in $W$ and columns in this level. Apply the deletion procedure to the
transpose using this column level as the graph and deleting only in
rows of $D$, with
\[
 K'=\left\lceil\frac{R}{16w_D n^{u-b}}\right\rceil
      \gtrsim n^{d-\theta},\qquad \theta=a+\eta-b-\delta .
\]
Each lost ordered pair of columns in a row can occur in either row
position of a rectangle, with fewer than $2n^{u-b}$ choices of the other
row in each position. Thus at most $8 w_D(K'-1)n^{u-b}\le R/2$
rectangles are lost. Writing $M'$ for the new row Gram matrix, we have
$\sum_W (M'_{yz})^2\gtrsim|W|n^{2p}$. By the power mean inequality and
\eqref{eq:mom} summed over levels with first rows in $D$,
\[
 n^{i+u-\eta+3p/2}\asymp |W| n^{5p/2}
    \lesssim \sum_W (M'_{yz})^{5/2}
    \lesssim n^{i+s+d/2+(2b+5\theta-\mu-\delta)/2}.
\]
Thus $3\mu\le8a+7\eta-3b-6\delta$, proving \eqref{eq:rev}.

\subsection{The two factors}
\begin{proof}[Proof of Proposition~\ref{prop:inc}]
Apply deletion to all columns with $K=\lceil n^{i+u-\eta}/(4w)\rceil$,
so at least half of $\sum_W M_{yz}$ survives. By Cauchy--Schwarz,
\[
 \sum (N^\circ)^2=\sum(M^\circ)^2\gtrsim |W|n^{2p}\asymp n^{i+u+p-\eta},
\]
summing powers of entries. Choose $V$ carrying a logarithmic share of this
second moment, with $T$ all columns. For $Q$ in \eqref{eq:pairCS} write
$A=d-q$, $\sum_Q M^\circ=n^{i+u-\gamma}$ and
$H_Q=n^{i+u+s-\rho}$. Thus $\rho\ge0$ and
$\gamma\ge\gamma_0=(6\mu-11A)/7$ by \eqref{eq:rev}.

\paragraph{A saving for $Z_Q$.}
For $D_y=\{z:(y,z)\in Q\}$, the cubic bound and Cauchy--Schwarz give
\[
 \sum_t|D_y\cap C_t|^2\lesssim n^{(d+s)/2}|D_y|^{3/2}.
\]
By \eqref{eq:rev} on any $k=n^{i-d-\delta}$ rows as first rows in
$I^\circ$, $\sum_{y\text{ in these rows}}|D_y|\lesssim
n^{i+u-q-\gamma_0-6\delta/7}$ for $\delta\ge0$.
On a dyadic class of $k$ such rows, the sum of the $3/2$ powers is
at most a constant times $k^{-1/2}$ times the $3/2$ power of this
degree sum. The net exponent of $\delta$ is $-11/14$.
Thus $\sum_y|D_y|^{3/2}\lesssim n^{i-d+3(u+A-\gamma_0)/2}$
by dyadic subdivision, using the global first moment for $k>n^{i-d}$.
Writing $Z$ for $M^\circ$ restricted to $Q$ gives
\[
 \|ZI\|_F^2\lesssim n^{2q+(d+s)/2+i-d+3(u+A-\gamma_0)/2}
         =n^{i+L+s-(A+3\gamma_0-\mu)/2}.
\]
Combining $Z_Q=\langle ZI,MI\rangle_F$ with \eqref{eq:walk} gives
\[
 Z_Q\lesssim n^{i+L+s-\tau},\qquad
 \tau=\max(0,(11\mu-26A)/28).
\]

\paragraph{A bound for $H_Q$.}
In the expansion
\[
 H_Q=\sum_{t,t'} N^\circ_{tt'}
       |Q\cap(E_t\cap E_{t'})^2|
\]
choose a level $V$ of $N^\circ$ at $m=n^{u-B}$ contributing a logarithmic
share of $H_Q$. Make a second dyadic selection on the sizes of
$V_t=\{t':(t,t')\in V\}$. Retain a logarithmic share of the same sum,
and call the selected first columns $T$. Restrict $V$ to the retained
pairs, so $|V_t|\asymp|V|/|T|$ for $t\in T$.
Write $|V|m^3=n^{i+u+s-\psi}$ and $|T|=n^{i-u-\Delta}$. Thus
$0\le\psi\le\rho$. Apply \eqref{eq:mom} to the original deletion
on all columns, counting only pairs with first column in $T$.
Its proof uses only the bound on $\sum_{t\in T}|E_t|^2$ and the
existence of $K$ chosen neighbors on $T$. Hence
$B\le L_0+2\psi-\max(\Delta,0)$.

Let $R_t$ be the restriction of $I^\circ$ to rows $E_t$ and columns
$V_t$, $e_{ty}$ its row degrees, and $e_0=s-u+2B$. Then
\[
 \sum e_{ty}\lesssim n^{i+e_0-\psi},\qquad
 \sum e_{ty}^3\lesssim n^s\sum_t|V_t|^2
     \lesssim n^{i+3e_0-2\psi+\Delta}.
\]
Here the first sum is at most $2m|V|$ and the second estimate uses
\eqref{eq:3} on the transpose and $\sum_t |V_t|^2\asymp |V|^2/|T|$.
Dividing the retained part of $H_Q$ by at most $2m$ gives
\[
 \sum_t \sum_{(y,z)\in Q\cap E_t^2}(R_tR_t^\top)_{yz}
             \gtrsim n^{i+s+B-\rho}.
\]
Select a logarithmic share of this sum where the local codegrees
are at level $n^{p'}$ and the larger of the two row degrees is at
level $n^{e_0+D}$. By symmetry, we can take the first row to have the larger degree.
Since at most $\sum_Q M^\circ=n^{i+u-\gamma}$ terms are eligible,
$p'\ge s-u+B+\gamma-\rho$.

Form a block diagonal matrix with blocks $R_t$, discarding rows above
the selected degree range. The hereditary conditions persist, since
pairs from distinct blocks have zero codegree. If fewer than half the pairs
of a list are from distinct blocks, one block contains at least half the list.
Also, deleting rows leaves
the codegrees between remaining rows unchanged. Apply \eqref{eq:rev}
to the selected pairs with row and column bounds $e_0+D,u-B$ and
size exponent $i+e_0-\psi$. The mass loss is at most $\rho-\psi$.
By the cubic bound on $e_{ty}$ the first rows have a further loss of at
least $\delta=\max(0,2D+\psi-\Delta)$ in their number of ones.
Indeed, on these rows the first moment is at most $n^{-2(e_0+D)}$
times the third. The local value of $a$ is at most
$B+D-\gamma+\rho$, and $\mu=B+D$ with the indicated
bounds on the two degrees. Thus \eqref{eq:rev} gives
\[
 11\gamma\le 5B+18\rho-7\psi+5D-6\delta.
\]
Now $10D-12\delta\le5(\Delta-\psi)$. Hence
\[
 22\gamma\le10L_0+36\rho+\psi-5|\Delta|\le10L_0+37\rho.
\]

\paragraph{Conclusion.}
For the initial $V$, \eqref{eq:J} gives $J\gtrsim n^{i+2u+p-3\eta}$.
Insert the two bounds into \eqref{eq:pairCS} to obtain
$4a+6\eta-2\mu\ge A+\rho+\tau$. Consequently
\[
 37(4a+6\eta-2\mu)+10 L_0\ge37(A+\tau)+22\gamma
          \ge \frac{517}{26}\mu .
\]
For $\mu\le0$ the proposition follows directly from $a,\eta\ge0$ up to $o(1)$.
For $\mu>0$ the last comparison follows by substituting
$\gamma\ge(6\mu-11A)/7$ and minimizing the piecewise linear expression
at $A=11\mu/26$. Rearranging gives $4368a+7072\eta\ge2701\mu$.
\end{proof}

\section{The final comparison}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{thm:strong}]
Return to $G$ from Section~\ref{sec:marked}. On a level $U$ of $r$ at $n^u$ with $|U|=n^\ell$, let the rows of $I$ be $X\in W'$ and the columns $t\in U$, with entry $1$ if $X-t\in B$. A common column gives a representation of the row difference in $B$, and conversely a common row gives a representation of the column difference. The initial deletion in Section~\ref{sec:marked} provides the row bound for $d=\ell+u-1$. Put $L=d+u$ and $g=L-1$.

For a collision with shift $t$, the unshifted pair $(X,Y)\in G$ is in column $t$ on both rows, and there are $r(t)$ choices for the last two labels. Drop the requirement $(X-t,Y-t)\in G$ for an upper bound. Summing by shift and taking a level that carries a logarithmic share gives
\[
           n^{2+s-\sigma}= K_G\lesssim n^u\sum_G M_{XY}= n^{1+L+u-\delta}.
\]
Here the last equality defines $\delta\ge0$ up to $o(1)$ by the degree bounds. Set $\rho=s-u-g\ge0$ by $|U|n^{3u}\le\sum r^3$. Consequently $\rho+\delta\le\sigma$.

The squared mass of $U$ is $\asymp n^{2+g}$. By \eqref{eq:transfer} some level of $r$ at $n^{v'}$ with pair count $n^{2-b'}$ has $v'-b'\ge g$ and $v'\le s-u$. Thus by \eqref{eq:alllevels}
\[
  2\alpha+2\beta-1\ge v'-2b'\ge 2g-(s-u)=s-u-2\rho .
\]
Take $i=1+d$. Choose a symmetric subset $W\subseteq G$ on a level
$M_{XY}\asymp n^p$ carrying a logarithmic share of $\sum_G M_{XY}$.
Thus $\eta=\delta$ up to $o(1)$ and $p\ge g+b-\delta$.
Since $d-g=1-u$ and $\mu=1-u-\rho$, Proposition~\ref{prop:inc} gives
\[
 4368b\le1667(1-u)+2701\rho+11440\delta
     \le1667 R_0+6035\rho+11440\delta .
\]
Here $1-u\le R_0+2\rho$. Since $\rho+\delta\le\sigma$ and
$z=R_0/2-b$, we conclude
\[
 \sigma+\tfrac{4368}{11440}z\ge\tfrac{47}{1040}R_0.
\]
As $z\ge0$ and $4368/11440<0.44$, combining with \eqref{eq:basic} gives
\[
 2\alpha+3\beta-2+
      \left(\tfrac12-\tfrac14\xi-\tfrac{47}{1040}\right)R_0\ge0 .
\]
Using $\xi>0.43658$, the coefficient of $R_0$ is less than $28/81$.
Indeed the margin from this substitution is $3437/210600000$.
Increase the coefficient to $28/81$ since $R_0\ge0$, and multiply by $81$.
It follows that $190\alpha+299\beta\ge190$, giving
$S^{190}P^{299}\gtrsim n^{679}$.

The reduction in Section~\ref{sec:intro} completes the proof.
\end{proof}

\end{document}